\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[margin=30mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Four collinear points in affine space over the field of five elements},
 pdfauthor={Mack Grenfell},pdfsubject={Version 2. AI-generated mathematics and writing. Computer-assisted bounds over F5},
 linkcolor=ink,citecolor=ink,urlcolor=ink}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3ex plus -.4ex minus -.2ex}{1.3ex}{\large\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F_5}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\lead}[1]{\par\medskip\noindent{\color{ink}\bfseries #1.}\enspace}
\newcommand{\file}[1]{\texttt{\small #1}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Four collinear points in affine space\\over the field of five elements\par}
\vspace{9pt}
{\large Mack Grenfell\enspace{\small\itshape contributor}\hfill{\normalsize Version 2\quad 22 December 2026}\par}
\endgroup
\vspace{13pt}
\noindent\begingroup\small\textbf{Abstract.}
How many points can one select in $\F^n$ if every affine line must miss at least two?
We give a construction with exponential base greater than $3.53146698513589$.
Two extra projective directions introduce four exceptional cycles.
Pairing coordinates turns these into a small weighted coding problem.
In dimension four we give a $146$-point example and rule out $191$ points by combining a census of large three-dimensional sections with a quartic on the space of affine forms.\par\endgroup

\section{Results}
Call a subset of $\F^n$ \emph{admissible} if it meets each affine line in at most three points. Write $R(n)$ for the maximum size of such a set, with $R(0)=1$. Four distinct points on a line over $\F$ form a four-term arithmetic progression in some order. Indeed, start immediately after the missing point in any cyclic traversal of the line. We may thus forbid nonconstant progressions.

\begin{theorem}\label{lower}
Put $u=3.50610105332538$, $v=6.2083273077165$ and
\[
 h=\sqrt{79+u+4v},\qquad \gamma=\bigl(u(34+h)\bigr)^{1/4}.
\]
There is an absolute $c>0$ such that $R(n)\ge c\gamma^n$ for every integer $n\ge0$.
In particular $\lim_{n\to\infty}R(n)^{1/n}\ge\gamma>3.53146698513589$.
\end{theorem}

\begin{theorem}[Computer-assisted]\label{upper}
We have $R(3)=42$ and $146\le R(4)\le190$.
In dimension three the admissible sets of sizes $41$ and $42$ have respectively $7{,}425$ and $49$ affine equivalence classes.
\end{theorem}

Products of admissible sets are admissible, since a nonconstant progression has a nonconstant projection to some factor. This gives supermultiplicativity and the limit in Theorem~\ref{lower} by applying Fekete's lemma to $\log R(n)$.

Version 1 \cite{v1} gave base $3.524270839211$ and the interval $[146,196]$. The construction in Sections~\ref{rays}--\ref{assembly} needs just two five-letter tables and small geometric checks. The finite searches for Theorem~\ref{upper} play no part in that construction.

The upper bound has two steps. First we rule out a hyperplane holding $42$ points by studying two families of sections through planes in it. Then a putative $191$-point set forces whole pencils of $41$-point sections. A derivative of a quartic associates to one of these sections a point common to all its eleven-point planes. This cuts the list of possible sections from $7{,}425$ to $56$.

The accompanying repository includes the tables, orbit lists, source code and reproduction instructions. Sections~\ref{census} and~\ref{two} describe the large enumerations needed for the upper bound.

\vfill
\noindent\begingroup\small\textbf{Provenance and verification.}
Mack Grenfell is the contributor. AI systems generated most of the mathematics, code and text. OpenAI Codex prepared and checked this revision. The census and the exclusion of $42$-point hyperplanes rely on earlier full runs, partially replayed for this revision. Lean checks selected lemmas. No human mathematical verification, full formal certification, peer review or priority is claimed.\par\endgroup

\newpage
\section{Two more projective directions}\label{rays}
Let $C=\Z/4\Z$. A \emph{cyclic line} in $C^m$ is the set of four words $y+te$ with $t\in C$ and $0\ne e\in\{0,1\}^m$. We call a code \emph{free} if it contains no cyclic line. Let $\rho(m)$ be its largest possible size. The binary restriction on $e$ matters here. For the related problem with unrestricted directions see Elsholtz and Pach \cite{ep}.

Take the $156$ vectors in $\F^4$ whose first nonzero entry is one, in lexicographic order starting at index zero. The $44$ indices following the size in \file{pg44.txt} give a set $U$ meeting every projective line in at most three points. Edel and Landjev \cite{el} reported a set of this size. The certificate used here comes from a separate search and was supplied with \cite{v1}.

\lead{The earlier construction}
Use blocks $2^s r$, with $s\in C$ and $r\in U$. A varying block of a progression must lie on a line through zero. Otherwise its four points project injectively to one projective line. On a ray the scalars, in progression order, are $a,2a,3a,4a$ with $a\ne0$. Reorder the four words by the same permutation
\[
 (0,1,2,3)\longmapsto(0,1,3,2).
\]
The reordered exponents advance by one in every moving block. Using a free code for the exponents therefore gives $R(4m)\ge44^m\rho(m)$.

\lead{The enlarged alphabet}
Adjoin indices $95$ and $134$. Call the twelve directions below active, numbering them by letters $i$. Multiply the original representative in column $i$ by $2^{-p_i}$. Keep the other $34$ representatives unchanged.
\begin{center}
\small\setlength{\tabcolsep}{5.0pt}
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}\toprule
Letter $i$&0&1&2&3&4&5&6&7&8&9&10&11\\
Direction&6&14&17&24&47&70&95&103&120&126&134&137\\
$p_i$&2&2&2&0&1&2&3&2&1&1&0&0\\\bottomrule
\end{tabular}
\end{center}
For each representative $r$ allow all four scalars. Each of the $184$ blocks has a unique expression $2^s r$ with $r$ so chosen.
For each ordered pair of distinct blocks $x,y$ the checker \file{lower.py} forms $2y-x$ and $3y-2x$. Exactly $312$ pairs give progressions in the alphabet. After the same reordering as above they have the following description.

\begin{itemize}
\setlength{\itemsep}{3pt}
\item In $248$ progressions the exponents read $s,s+1,s+2,s+3$.
\item In $64$ the exponent is constant. The active letters, up to cyclic rotation, follow one of four directed cycles.
\begin{equation}\label{cycles}
 (6,8,0,5),\qquad (9,5,10,1),\qquad (2,11,9,6),\qquad (4,7,10,3).
\end{equation}
Each cycle accounts for $16$ progressions. For example, a reordered block with letters $(8,0,5,6)$ belongs to the first cycle.
\end{itemize}
A change of exponent would give the binary direction supported on all changing exponents. Thus a free exponent code still forces the exponents to stay fixed. In that case, even when a block varies, it stays active. All four words have the same active positions. This is what allows us to pair those positions consistently.

\newpage
\section{Two bounds for cyclic codes}\label{codes}
Let $W(m)$ be the maximum weight of a free code for letter weights $(1,2,2,2)$, multiplied along each word and summed over the code. Set $\rho(0)=W(0)=1$.

\begin{lemma}\label{mass}
For every $m\ge0$,
\[
 \rho(m)\ge u^{m-4},\qquad W(m)\ge u^{-4}(6/v)^4v^m .
\]
\end{lemma}

\lead{The tables}
Each file below has $4^5$ symbols after removing whitespace. Read the word $x$ at position $\sum_{i=1}^5 4^{i-1}x_i$, counting from zero. A dot excludes it, a dash admits it as isolated and a digit admits it with that label in $C$. For each of $31$ directions set the first moving coordinate of the start to zero and try all $256$ starts.
In both tables the labelled words are exactly the union of the contained cyclic lines, and the labels increase by one around each such line.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Table&Admitted&Lines&Isolated&Labelled\\\midrule
\file{alphabet.txt}&563&94&292&271\\
\file{weighted.txt}&513&103&230&283\\\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Lemma~\ref{mass}]
First weight a word only by its first letter, using a nonnegative column $w$ of length four. Write $T_m(w)$ for the maximum total weight of a free code, with $T_0(w)=\max_i w_i$. In the first table, count the isolated words by first letter in a row $b$ and the labelled ones by label and first letter in a matrix $M$ (label indexes the row). This gives
\[
 b=(82,71,71,68),\qquad M=\begin{pmatrix}
 16&14&19&18\\20&21&13&20\\12&22&17&16\\8&19&18&18
 \end{pmatrix}.
\]
The recurrence of \cite{v1} gives, for $m\ge5$,
\begin{equation}\label{rec}
 T_m(w)\ge (bw)\rho(m-5)+T_{m-4}(Mw).
\end{equation}
After an isolated word append an optimal ordinary code of length $m-5$. For a labelled word require its label followed by the suffix to lie in a single optimal code for $T_{m-4}(Mw)$. The total weight of the preimages of label $j$ is $(Mw)_j$. On a cyclic line an isolated block must be constant, forcing the suffix to move. A labelled block either stays fixed or advances its label by one, so compressing it preserves a nonconstant cyclic line. Both possibilities are excluded.

Use the row
\[
 f=10^{-15}(869325792855114,\ 911006190741972,\ 
 857424021403299,\ 868345048324995).
\]
Direct multiplication gives $f>0$, $f\one=u$ and $b+fM\ge u^4f$ entrywise.
Thus $T_m(w)\ge u^{m-5}fw$ for $0\le m\le4$, since $\max w_i\ge fw/u$.
For $m\ge5$ the induction hypothesis gives $\rho(m-5)=T_{m-5}(\one)\ge u^{m-9}$. Hence \eqref{rec} gives at least $u^{m-9}(b+fM)w\ge u^{m-5}fw$, as required.

\newpage
In the second table the isolated words have product weight $4041$ in total and the labelled words $5912$. Take $q$ blocks of five. For each pattern of $k$ labelled blocks, constrain their labels by a uniformly translated optimal free code of length $k$. Every label word passes with probability $\rho(k)/4^k$. Every translate works, since a moving block must be labelled throughout and a putative line induces a nonconstant cyclic line of labels in a single pattern. The maximum is at least the mean, giving
\begin{align*}
 W(5q)&\ge\sum_{k=0}^q\binom qk4041^{q-k}1478^k\rho(k)\\
      &\ge u^{-4}(4041+1478u)^q\ge u^{-4}v^{5q}.
\end{align*}
Here $1478=5912/4$ and $v^5<4041+1478u$ by rational arithmetic.
On the remaining $r<5$ letters take all nonzero symbols. This factor is free and contributes $6^r\ge (6/v)^4v^r$, proving the second bound.
\end{proof}

\section{Pairing the active positions}\label{assembly}
Pair the active positions in order, fixing the last active letter to zero if one is left over. Encode a pair $(a,b)$ by $12a+b$. Of the $144$ symbols retain all except
\[
\begin{gathered}
6,\ 10,\ 18,\ 22,\ 30,\ 34,\ 42,\ 46,\ 58,\ 65,\ 67,\ 69,\ 73,\ 74,\ 75,\ 80,\ 89,\\
91,\ 93,\ 102,\ 106,\ 113,\ 115,\ 117,\ 120,\ 121,\ 122,\ 123,\ 124,\ 128,\ 131,\ 138,\ 142.
\end{gathered}
\]
In either slot there are $12$ constant patterns and $16$ rotations in \eqref{cycles}. Pair them, omit the constant pairs and divide by simultaneous rotation. This gives $(28^2-12^2)/4=160$ possible moving cycles. Exactly nine use only the $111$ retained symbols.
\begin{center}
\begin{tabular}{@{}crrl@{}}\toprule
Row&First cycle&Second cycle&Common symbol\\\midrule
1&$(0,60,72,96)$&$(24,132,108,72)$&72\\
2&$(4,64,76,100)$&$(28,136,112,76)$&76\\
3&$(11,71,83,107)$&$(35,143,119,83)$&83\\
4&$(48,53,54,56)$&$(50,59,57,54)$&54\\
5&$(17,118,61,129)$& &\\\bottomrule
\end{tabular}
\end{center}
\begin{center}
\begin{tikzpicture}[x=1.37cm,y=.75cm,every node/.style={inner sep=2pt,font=\small},
  edge/.style={-{Stealth[length=1.7mm]},draw=ink,line width=.56pt}]
\node (o) at (0,0) {\bfseries 72};
\node (l) at (-1,1) {96}; \node (m) at (-2,0) {0}; \node (n) at (-1,-1) {60};
\node (r) at (1,1) {24}; \node (s) at (2,0) {132}; \node (t) at (1,-1) {108};
\foreach \a/\b in {o/l,l/m,m/n,n/o,o/r,r/s,s/t,t/o}{\draw[edge] (\a)--(\b);}
\node[anchor=west,align=left,text=slate] at (2.65,0) {In row 1 the symbol 72 has label 0.\\
Following each arrow adds one.\\Both 96 and 24 have label 1.};
\end{tikzpicture}
\end{center}
The rows are disjoint. In each of the first four, start at the common symbol and label around the cycles as above. The multiplicities are $(1,2,2,2)$. In row 5 label from any starting symbol, giving multiplicities $(1,1,1,1)$. Each of the other $79$ symbols forms a singleton part.

\newpage
\lead{Counting the choices}
For $q$ pairs, prescribe in each coordinate either a row or an isolated symbol. For each row impose one free code on the labels in its positions, taking every preimage of each allowed word. Choose a code maximizing $W$ for each of the first four rows and $\rho$ for row 5. Along a reordered progression each position keeps its part, since a moving pair follows one of the nine cycles. If any pair moves, the labels on its row give a forbidden cyclic line.

Let $n_0$ count isolated positions and $n_i$ the positions in row $i$. Summing over patterns and applying Lemma~\ref{mass}, the number of choices is at least
\begin{align*}
 &\sum_{n_0+\cdots+n_5=q}\binom q{n_0,\ldots,n_5}
     79^{n_0}\rho(n_5)\prod_{i=1}^4 W(n_i)\\
 &\hspace{25mm}\ge c_0(79+u+4v)^q,\qquad c_0=u^{-20}(6/v)^{16}.
\end{align*}
For $j$ active positions we have $q=\lfloor j/2\rfloor$, hence at least $c_0h^{j-1}$ choices, including $j=0$.

\begin{proof}[Proof of Theorem~\ref{lower}]
In $m$ blocks use a free exponent code of size $\rho(m)$, independently of the representatives. Choose the active positions arbitrarily and use the pairing rule on them. At each remaining position choose any inactive representative. By Section~\ref{rays} the exponents must be constant along a progression. The active pattern is then fixed. The pairs cannot move by the preceding argument, the leftover letter is fixed and no inactive representative can move by \eqref{cycles}. Thus the progression is constant. Uniqueness of the representation gives
\[
 R(4m)\ge \rho(m)\sum_{j=0}^m\binom mj34^{m-j}c_0h^{j-1}
 \ge u^{-4}c_0h^{-1}\gamma^{4m}.
\]
Padding with up to three zero coordinates gives $c=u^{-4}c_0/(h\gamma^3)$. For $g=3.53146698513589$ the exact tests give $0<g^4-34u$ and
$(g^4-34u)^2<u^2(79+u+4v)$. This proves the strict inequality.
\end{proof}

\section{A census in three dimensions}\label{census}
A plane will mean an affine plane of dimension two. It has capacity $11$. Indeed its $30$ lines give $150$ forbidden four-subsets. Mark every superset of these among the $2^{25}$ masks. The largest unmarked masks have size $11$. At sizes $9,10,11$ the counts are $315{,}500$, $96{,}600$ and $9{,}000$, respectively.

Let $m=41$ or $42$. In three dimensions each point lies on $31$ planes and two distinct points lie together on six. The sum of squared sizes over all plane sections is therefore $31m+6m(m-1)$. Among the $31$ parallel classes some class has section sizes satisfying
\begin{equation}\label{profile}
 11\ge a\ge b\ge c\ge d\ge e\ge0,\quad
 \sum s=m,\qquad 31\sum s^2\ge m(6m+25),
\end{equation}
where both sums run over the five entries with multiplicity.

\newpage
Enumerating \eqref{profile} gives $42$ profiles for $m=41$ and $32$ for $m=42$. In both cases $a\ge10$, $b\ge9$ and $c\ge7$. Write a point as $(z,t)\in\F^2\times\F$. Put the largest two sections at $t=0,1$. We may act by
\[
 (z,t)\longmapsto (Lz+(1-t)v+tw,t),\qquad L\in\mathrm{GL}_2(\F).
\]
Use one affine representative for the first mask and one for the second under translations and linear parts preserving the first up to translation. Try all three positions of the third largest section and both orders for unequal final sizes. For $(m,a,b)=(41,10,9)$ or $(42,11,9)$ the sole profile is $(a,9,9,9,4)$. Put $a$ and $4$ at levels $0$ and $4$ first. It suffices to take the third mask at level $2$.

\lead{Completion}
Try each admissible third mask. On each of the $625$ transverse lines $(z+tw,t)$, three hits forbid both remaining points and two hits forbid choosing both. Fewer hits impose nothing. Enumerate the fourth mask point by point, enforcing these bans and the planar condition, then every allowable fifth mask of the required size. These tests cover every line. The following are the recorded counts from \file{enum.cpp}, with repetitions among outputs.
\begin{center}
\small\begin{tabular}{@{}ccrrr@{}}\toprule
$m$&$(a,b)$&Mask pairs&Third masks&Outputs\\\midrule
41&$(10,9)$&101\,958&32\,167\,749\,000&16\,248\\
&$(10,10)$&31\,213&38\,588\,631\,900&212\,840\\
&$(11,9)$&9\,578&9\,065\,577\,000&21\,220\\
&$(11,10)$&2\,927&7\,319\,841\,600&58\,772\\
&$(11,11)$&281&971\,641\,800&13\,858\\\midrule
42&$(10,10)$&31\,213&38\,588\,631\,900&2\,170\\
&$(11,9)$&9\,578&3\,021\,859\,000&21\\
&$(11,10)$&2\,927&3\,618\,650\,100&557\\
&$(11,11)$&281&971\,641\,800&194\\\bottomrule
\end{tabular}
\end{center}

\lead{Identification}
Translate the centroid to zero, possible since $5\nmid m$. For each ordered basis of linear forms take the three ordered profiles (counts at $0,\ldots,4$), then the transformed set. Maximize the tuple lexicographically with a fixed order on sets. This is invariant under affine equivalence and is attained by an affine map. The lists \file{orbits41.txt} and \file{orbits.txt} contain $7{,}425$ and $49$ classes. A separate search, \file{dfs.cpp}, grows the third mask pointwise. Disjoint conflicting pairs between the last levels force distinct omissions. It tries all three third positions even in the exceptional profiles.

Both searches give the same classes. Checking all $775$ lines on each representative verifies admissibility. Adding one point to the smaller representatives recovers precisely the larger classes. For each larger representative every omitted point lies on a line already containing three selected points. This proves $R(3)=42$ given completeness of the census.

\newpage
\lead{Counting back from the lists}
There is a useful check on the total number of outputs. Fix a representative $S$. For each plane direction satisfying \eqref{profile}, choose an ordered pair of levels of sizes $a,b$. This fixes the new coordinate $t$. Let $\ell$ count the permissible placements of the third mask of size $c$ in this actual configuration, using the exceptional rule if required. Let $s$ be the number of common linear parts preserving both of the first two masks up to translation. The contribution of $S$ is
\[
 \frac{1}{|\operatorname{Aut}_{\rm aff}(S)|}\sum \ell s .
\]
Indeed, for fixed $t$ the number of maps taking the first two masks to their prescribed pair is the size of the pair stabilizer. Each linear part allows unique translations, since a nontrivial translation preserving a nonempty mask would give a whole line. Maps yielding the same output with its marked third position differ by an automorphism of $S$.

The reverse count in \file{audit.cpp} recovers every row of the table. At size $41$ it gives $322{,}938$ records, or $355{,}452$ with all third positions as in the second search. The latter count also agrees with the second classification log. These checks test consistency. They cannot detect a class missed by both searches and omitted from their totals.

\section{Extensions through a rich plane}\label{anchors}
Now work in $\F^4$ with an admissible set $S$ of size $N$. A hyperplane has dimension three and we call a plane \emph{rich} if it contains eleven points of $S$. The six hyperplanes through a rich plane $P$ cover every point outside $P$ once, so
\begin{equation}\label{pencil}
 \sum_{H\supset P}|S\cap H|=N+55.
\end{equation}
Call these six hyperplanes the pencil through $P$.

\lead{Lists with a prescribed plane}
Fix the eleven points on $P$, identified with $\F^2$. To list the possible sections of size $41$ or $42$ in coordinates $(u,t)$, with $P$ at $t=0$, take each census representative and each of its rich planes. Try every affine isomorphism from $P$ to that plane carrying the prescribed mask to its selected points. There are $25\cdot24\cdot20$ affine plane maps to test. The image of the transverse basis vector under the linear part can be any of $125-25=100$ vectors outside the plane's direction space. This lists every extension. Retain only the selected cells off $P$, removing duplicates.

The $9{,}000$ plane masks have two affine types. One list per type suffices, by transporting it through a planar isomorphism on all levels. Here and below the types are ordered by their numbers of size-$42$ extensions.
\begin{center}
\begin{tabular}{@{}lrr@{}}\toprule
Section size & Type I & Type II\\\midrule
41 & 7\,337\,000 & 8\,999\,300\\
42 & 51\,600 & 79\,800\\\bottomrule
\end{tabular}
\end{center}

\newpage
\section{Two intersecting rich planes}\label{two}
\begin{lemma}\label{no42}
An admissible set of size $190$ in $\F^4$ has no hyperplane section of size $42$.
\end{lemma}
\begin{proof}
Suppose $H$ has $42$ points. In each of the $49$ classes choose two nonparallel rich planes $P,Q$ in $H$. The computation chooses a pair with three selected points on the common line. Take coordinates with $H$ given by $t=0$ and the two planes cut out there by $x=0$ and $y=0$. The other hyperplanes in their pencils are
\[
 A_i:\ x=it,\qquad B_j:\ y=jt,\qquad i,j\in\F.
\]
Give a section of size $s$ weight $\max(0,s-40)$. By \eqref{pencil} each family of five has total weight at least $245-42-200=3$. Thus each has at least two positive sections.

\lead{Fixing a section}
Shear $y$ by a multiple of $t$ to make a chosen positive $B$-section $B_0$. The transformations
\[
 (x,y,z,t)\longmapsto(x+rt,y,z+st,at),\qquad a\ne0,
\]
fix $H$ pointwise, preserve $B_0$ and permute the $A$-slopes. Take one representative of each orbit of its masks under this group of order $100$. The lists in Section~\ref{anchors} give $73{,}370$ and $89{,}993$ representatives of size $41$, and $516$ and $798$ of size $42$.

\lead{Testing a pair}
For each $A_i$ require exact agreement with $B_0$ on their intersection. For two positive sections $A_i,A_j$, $i\ne j$, use lines
\[
 (x+tu,y+tv,z+tw,t),\quad (x,y,z,0)\in S,\quad xy\ne0 .
\]
Their meeting times with $A_i,A_j,B_0$ are $x/(i-u),x/(j-u),-y/v$. Use only defined, pairwise distinct times. If all three intersections are selected, the start completes a forbidden four. Discard the pair in that case. For each surviving pair test every other $B_k$ separately. Require agreement with both $A$-sections and apply the same line test to $H,A_i,B_0,B_k$ and $H,A_j,B_0,B_k$, exchanging $x,y$ after subtracting $it$ or $jt$ from $x$. Sum the largest available weights for the four $k\ne0$, using zero if no positive mask fits. Together with $B_0$ this must reach three. Ignoring conflicts between different $B_k$ can only increase this upper estimate.

\lead{Coverage}
First take $B_0$ of size $42$. Try every pair involving a $42$ on the $A$ side and another positive section. If all positive $A$-sections have size $41$, at least three are needed. Partition the five slopes into parts of sizes three and two. Some two of the three lie in one part, so the four within-part pairs suffice. Repeat with $P,Q$ exchanged. If both passes fail, neither side has a $42$. Now take $B_0$ of size $41$ and use the same four pairs. All three passes fail in all $49$ cases in \file{bifan.cpp}. The recorded search tests $4{,}197{,}092$ choices of $B_0$. Of $32{,}642{,}438$ pairs surviving the first line test, none reaches the required weight.
\end{proof}

\newpage
\section{The quartic on affine forms}\label{quartic}
Suppose now $N=191$. A $42$-section would persist on deleting one point outside it, contrary to Lemma~\ref{no42}. Hence all sections have size at most $41$, and \eqref{pencil} forces \emph{all six} through any rich plane to have size $41$.

On the five-dimensional vector space of affine forms define
\[
 F(f)=\sum_{x\in S} f(x)^4,\qquad G(f)=D F_f(\one)=4\sum_{x\in S}f(x)^3
\]
over $\F$, where $\one$ is the constant form one. For nonconstant $f$, Fermat's identity gives $F(f)=41-|S\cap\{f=0\}|$ in the field, since $191\equiv41$. Call a $41$-section \emph{regular} if $G(f)\ne0$ for a defining form. Scaling the form preserves regularity.

\begin{lemma}
There is a regular section. All rich planes in any one regular section have a common point. Every such plane belongs to at least three regular sections.
\end{lemma}
\begin{proof}
For each of the $156$ projective directions of linear forms choose a representative $v$. Set $d_j=41-|S\cap\{v=j\}|$. Their sum in each direction is $14$. Each pair belongs to a common level in $31$ directions. Summing the squares gives
\[
 \sum_{v,j}d_j^2=156(5\cdot41^2-82N)+125N+31N^2=22{,}694.
\]
Some direction has a deficit at least $12$, since otherwise the square sum in each is at most $11^2+3^2=130$. At a zero deficit $d_j$ regularity is equivalent to
\[
 \sum_i d_i(i-j)^3\ne0\quad\text{in }\F,
\]
by summing the cubes over the five field elements. If the deficit is supported at one level the test succeeds at every other level. For two levels the ratio of their differences from $j$ is injective in $j$, and cubing permutes $\F^\times$. Thus the test can fail at most once. For three levels the multiplicities are $12,1,1$. After an affine relabelling put them at $0,1,r$, respectively. For $r=2,3,4$, use $j=3,2,2$, respectively. The sums are $2,4,1$ modulo five.

Fix a regular $H=\{f=0\}$. Write any rich plane in $H$ as $f=g=0$ with independent linear parts. On the projective line spanned by $f,g$, the quartic $F$ vanishes at all six points. Thus its restriction is identically zero, so $D F_f(g)=0$. Also $D F_f(f)=4F(f)=0$. The linear functional $D F_f/G(f)$ takes value one on $\one$, hence is evaluation at the affine point
\[
 y=\frac{4\sum_{x\in S}f(x)^3 x}{G(f)} .
\]
Thus $y\in H$ and lies on every rich plane in it, whether or not $y$ is selected. Finally $G$ on the same projective line is a nonzero binary cubic, since $G(f)\ne0$. It has at most three projective zeros, giving at least three regular sections. Equivalently, the five values $H_t=G(g+tf)$ satisfy $\sum_t H_t=0$ and $\sum_t tH_t=-G(f)\ne0$, so at least two are nonzero. This is the form checked in Lean.
\end{proof}

\newpage
\section{Completing the four-dimensional bound}\label{last}
Every $41$-point class has at least one rich plane. Of the $7{,}425$ classes, exactly $56$ have a point common to all rich planes. Checking the $125$ possible points in each gives
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Number of rich planes &1&2&3&4&5&6\\
Classes with a common point&3&3&22&11&11&6\\\bottomrule
\end{tabular}
\end{center}
\lead{Two or more planes}
In each of the $53$ classes choose two rich planes. They intersect by concurrence. Use Section~\ref{two} with the extension lists restricted to the $56$ classes, all of weight one. Each pencil needs two more regular sections besides $H$. Fix one as $B_0$, try all ten pairs on the $A$ side and require at least one more compatible $B_k$. The implementation \file{radial.cpp} finds $28$ triples $(B_0,A_i,A_j)$ after the first line test and none after the extra section. A separate implementation, \file{crosscheck.cpp}, chooses the planes in a different order and tests lines by direct substitution. It finds nine triples and again no extension.

\lead{A single plane}
Fix a rich plane of a regular section. At least three sections through it must now come from the three remaining classes. Write the space as $W\oplus\F^2$ with $W=\F^2$ and the plane at the origin of the last factor. The three classes use just one plane type. Send two regular directions to the axes. Independent shears into $W$ and scalings on the axes give six mask choices on each. These maps fix the common plane pointwise. For the third, use any nonzero slope $c$ and any of the $600$ masks. This gives $6^2\cdot4\cdot600=86{,}400$ cases.

Each remaining slope must contain $30$ selected points off the plane. For any two selected points off the plane in different known directions, enumerate the other three points on their line by affine interpolation. If one is a third known selected point, ban the remaining cells. In any event at most one of the unknown cells on this line may be selected. Join these cells in pairs to record their incompatibility. For each case \file{crosscheck.cpp} rules out choosing $30$ cells per remaining slope. It subtracts forced omissions on disjoint cliques and, where necessary, branches on omitting a cell or taking it and deleting its neighbours. A slope with too few available cells fails immediately. The branching check visits $127{,}795$ nodes. No triple passes, contradicting the existence of a regular section.

The size-$146$ witness in \file{t4.txt} uses base-four codes with digit $j$ standing for $2^j$ in $\F$. Checking all $21{,}170$ ordered pairs for progression completions gives the lower bound. This completes Theorem~\ref{upper}.

\end{document}